\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amssymb,mathtools,tikz}
\usetikzlibrary{calc}
\usepackage[hmargin=2.3cm,vmargin=1.9cm]{geometry}
\usepackage[hidelinks]{hyperref}

\theoremstyle{plain}
\newtheorem{proposition}{Proposition}
\newtheorem{theorem}[proposition]{Theorem}

\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\q}[1]{\guillemotleft\,#1\,\guillemotright}
\newcommand{\gap}[2]{\href{https://github.com/Commutator-IO/GrothendieckArchivesProofs/blob/5fdd016fea92a4dba596c67d67f629f338539b1c/Grothendieck/NumberTheory/#1}{\nolinkurl{#2}}}
\newcommand{\gau}[2]{\href{https://github.com/Commutator-IO/GaussArchivesProofs/blob/5ee9dcd1dde66c9135b4fafc04e330760f5605eb/Gauss/NumberTheory/WerkeII_230.lean\#L#1}{\nolinkurl{#2}}}
\newcommand{\gaunew}[2]{\href{https://github.com/Commutator-IO/GaussArchivesProofs/blob/1c6b13f405d5627a7a739ea8414fe6bc2030fe81/Gauss/NumberTheory/WerkeII_230.lean\#L#1}{\nolinkurl{#2}}}
\newcommand{\eul}[2]{\href{https://github.com/Commutator-IO/EulerArchivesProofs/blob/98a7ff343be49587c43058dce7e637e98c50a978/Euler/Analysis/E157.lean\#L#1}{\nolinkurl{#2}}}

\title[Gauss, Grothendieck and the heptagon]{Gauss, Grothendieck and the heptagon:\\ one polynomial modulo $p$}
\author{Michel Hua}
\address{Independent researcher, Paris, France}
\email{michel@commutator.io}
\thanks{ORCID 0009-0002-8304-0683.}
\date{2 January 2027}
\subjclass[2020]{Primary 11R18; Secondary 11A15, 11T22, 51E15, 01A55, 01A60}
\keywords{Gaussian periods, cyclotomic polynomials, regular polygons, finite fields, Grothendieck archive}

\begin{document}

\begin{abstract}
In the posthumous eighth section of the \emph{Disquisitiones Arithmeticae}, Gauss says that the congruence $x^3+x^2-2x-1\equiv0$ is solvable modulo the primes $7n\pm1$ and modulo no others. It is also solvable modulo~$7$, where $2$ is a root. In folder~78 of his Montpellier archive, Grothendieck reduces the same polynomial modulo~$p$, and his formulas give this root, its multiplicity and its geometric meaning: a regular heptagon inscribed in a parabola. We set the two texts side by side. We then show that the explanation holds for all of Gauss's equations for the periods: for a prime~$\nu$, the equation for the $e$ periods of $f$ terms has modulo~$\nu$ the single root~$f$, with multiplicity~$e$. More generally, modulo a prime $p$ dividing~$n$, the equation for periods of any kind of the $n$-th roots of unity is a power of the one for the part of $n$ prime to~$p$, with roots multiplied by an integer; Gauss's case and Grothendieck's formulas are instances.
\end{abstract}

\maketitle

\section{The heptagon}

Let $\zeta=e^{2i\pi/7}$. The three numbers $\alpha_k=\zeta^k+\zeta^{-k}=2\cos(2k\pi/7)$, for $k=1,2,3$, are the roots of
\[
\Psi_7(x)=x^3+x^2-2x-1 .
\]
They can be read off the regular heptagon. If $s_0,s_1,\dots$ are its vertices, numbered in order, with the centre as origin, then
\begin{equation}\label{eq:rec}
s_{j+1}+s_{j-1}=\alpha_1\,s_j ,
\end{equation}
and the two star heptagons satisfy the same relation with $\alpha_2$ and $\alpha_3$ (Figure~\ref{fig:stars}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}
\foreach \k/\x/\v in {1/0/1.247,2/4.6/-0.445,3/9.2/-1.802} {
\begin{scope}[shift={(\x,0)}]
\draw[gray!60] (0,0) circle (1.5);
\draw[thick] (90:1.5) \foreach \j in {1,...,6} { -- ({90+\j*\k*360/7}:1.5)} -- cycle;
\foreach \j in {0,...,6} {\fill ({90+\j*\k*360/7}:1.5) circle (1.7pt); \node at ({90+\j*\k*360/7}:1.8) {\footnotesize$s_\j$};}
\fill (0,0) circle (1pt);
\node at (0,-2.3) {\small $\alpha_\k=2\cos(\ifnum\k=1 2\else\ifnum\k=2 4\else 6\fi\fi\pi/7)\approx\v$};
\end{scope}}
\end{tikzpicture}
\caption{The three regular heptagons over $\mathbb R$ and the three roots of $x^3+x^2-2x-1$.}
\label{fig:stars}
\end{figure}

We write $\Phi_n$ for the $n$-th \emph{cyclotomic polynomial}, the monic polynomial whose roots are the primitive $n$-th roots of unity, and $\varphi(n)$ for its degree, the number of integers between $1$ and $n$ that are prime to~$n$ (Euler's function). For $p$ prime, $\Phi_p(T)=1+T+\dots+T^{p-1}$ and $\varphi(p)=p-1$.

For $n\ge3$ let $\Psi_n$ be the monic polynomial with integral coefficients whose roots are the $2\cos(2k\pi/n)$ with $k$ prime to~$n$. Its degree is $\varphi(n)/2$, and it is related to $\Phi_n$ by
\begin{equation}\label{eq:psi}
\Psi_n(T+T^{-1})=T^{-\varphi(n)/2}\,\Phi_n(T).
\end{equation}
These polynomials are classical \cite{lehmer,watkins}. For which primes $p$ does $\Psi_7(x)\equiv0\pmod p$ have a solution? The first values are as follows.
\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{l|cccccccccc}
$p$ & 2 & 3 & 5 & \textbf{7} & 11 & 13 & 17 & 19 & 23 & 29\\\hline
roots & -- & -- & -- & \textbf{2} & -- & 7, 8, 10 & -- & -- & -- & 3, 7, 18\\
$p \bmod 7$ & 2 & 3 & 5 & \textbf{0} & 4 & 6 & 3 & 5 & 2 & 1
\end{tabular}
\end{center}

\section{Gauss, article 367}

Gauss treats the question in a text he did not publish, printed in 1863 in volume~II of the \emph{Werke} \cite{gauss} and studied by Frei \cite{frei}, who reads it as the beginning of a theory of function fields over a finite field. Its articles are numbered 330 to 375, and the article numbers below are always those of this text, not those of the \emph{Disquisitiones} of 1801, which partly coincide with them. He carries over to congruences the theory of periods of his seventh section. If $\nu$ is a prime and $\nu-1=ef$, the $\nu$-th roots of unity other than~$1$ fall into $e$ \emph{periods} of $f$ terms, which are the roots of an equation $Q=0$ of degree~$e$ with integral coefficients. His arguments give the following criterion, for a prime $p\ne\nu$: the congruence $Q\equiv0\pmod p$ has all its roots in $\F_p$ if and only if $p$ is an $e$-th power residue modulo~$\nu$\footnote{Lean: \gau{486}{splits_iff}. Gauss states the cases $e=2$ and $e=3$, and says that the others can be treated in the same way.}.

For $e=2$ he draws from it a third and a fourth proof of quadratic reciprocity, and remarks that the third is \q{eo magis attentione digna}, all the more worthy of attention, because its principles are \q{prorsus sunt diversa}, entirely different, from those of the first two (art.~366, p.~234). For $e=3$, article~367 (p.~235) gives an example with $\nu=7$:
\begin{quote}
\emph{Ita ex.\ gr.\ congruentia $x^3+xx-2x-1\equiv0$ secundum modulum primum quemcunque, qui est formae $7n\pm1$, resolvi potest, si vero aliam formam habeat, non poterit.}

\smallskip
Thus for example the congruence $x^3+xx-2x-1\equiv0$ can be solved for any prime modulus of the form $7n\pm1$, but cannot if the modulus has another form.
\end{quote}
Now $7$ is not of the form $7n\pm1$, and $8+4-4-1=7$.

The omission does not affect the theory. Article~360 (p.~229) opens the search for the divisors of $x^\nu-1$ with the remark that, if $\nu=p^k\lambda$, then
\begin{equation}\label{eq:360}
x^\nu-1\equiv(x^\lambda-1)^{p^k}\pmod p ,
\end{equation}
and concludes:
\begin{quote}
\emph{Unde manifestum est, eum tantummodo casum considerari oportere, ubi $\nu$ per $p$ non dividitur.}

\smallskip
Hence it is clear that only the case in which $\nu$ is not divisible by $p$ need be considered.
\end{quote}
The case $p=\nu$ is thus set aside from the start; it is the wording of the example, which speaks of any prime modulus, that is too wide. The omission passed into the editions. Dedekind, who edited the text, has a remark on this very example: he explains that the roots are the periods of two terms, and adds that the example is also on a separate leaf, where Gauss calls the main result of articles 362 and~363 the golden theorem, \q{der goldene Lehrsatz} \cite[p.~242]{gauss}. He says nothing of~$7$, although he notes that he corrected an inaccuracy in article~360. Maser's German translation of 1889 gives the sentence unchanged, and of Dedekind's remark only the first part \cite[pp.~624, 684]{maser}. Frei comments on the article but not on this example \cite[pp.~184--185]{frei}. The exact statement is known. Drake and Keating prove the condition on~$p$, with $p=7$ included, in a study of arcs in finite planes \cite[Lemma~3.13]{drake}, and Vandervelde finds the same three cases, with a triple root for $p=7$, for the polynomial $t^3-7t-7$ \cite[Cor.~10]{vandervelde}. Neither mentions Gauss's example\footnote{Lean: \gau{711}{example_367}, and \gau{982}{example_367_seven} for the triple root.}.

\begin{proposition}\label{prop:seven}
Let $p$ be a prime. The congruence $x^3+x^2-2x-1\equiv0\pmod p$ has three distinct roots if $p\equiv\pm1\pmod 7$, the single root $2$, a triple one, if $p=7$, and no root otherwise.
\end{proposition}

\begin{proof}
Let $p\ne7$, and let $\zeta$ be a primitive seventh root of unity in an algebraic closure of~$\F_p$. There the roots of $\Psi_7$ are the $\zeta^k+\zeta^{-k}$ for $k=1,2,3$; they are distinct because the discriminant of $\Psi_7$ is $7^2$. Raising to the power~$p$ sends $\zeta^k+\zeta^{-k}$ to $\zeta^{pk}+\zeta^{-pk}$, which is the same element if and only if $p\equiv\pm1\pmod7$, whatever $k$ is. So the three roots are all in $\F_p$, or none is. For $p=7$, expand: $(x-2)^3=x^3-6x^2+12x-8\equiv x^3+x^2-2x-1$.
\end{proof}

\section{Grothendieck, folder 78}

Folder~78 of the Montpellier archive, which the archivists call \emph{Poly\-gones r\'eguliers et poly\-n\^omes cyclo\-tomiques} and date \q{à partir de 1977} \cite{cote78}, studies regular polygons over an arbitrary field. It belongs, it seems, to the preparation of a course. For 1977--78 Grothendieck announced a graduate course (DEA) in Montpellier on the \q{géométrie arithmétique des polygônes réguliers}. The typed announcement \cite[p.~32]{cote75} proposes to study regular polygons over any field, then over any ring, and mentions the unexpected aspects that familiar notions take over finite fields, among them the centre of a regular polygon; for the heptagon modulo~$7$ we shall see it disappear. In folder~78 the cover on page~49 reads \q{Cours / Polygones réguliers / II}.

Such a polygon is described by the invariant $\alpha$ of the relation~\eqref{eq:rec}, and page~114 introduces the $\Psi_n$ by formula~\eqref{eq:psi}. The table of page~122 has $U^3+U^2-2U-1$ for $n=7$. Gauss is not named in our transcription of the folder, and nothing there suggests that Grothendieck had article~367 in mind. In all our transcriptions of the archive, his name hardly occurs outside the phrase \q{connexion de Gauss--Manin}.

The case that Gauss sets aside is the one treated on pages 123 and~124. Grothendieck writes $n=p^rn'$ with $n'$ prime to~$p$, and obtains\footnote{Lean: \gap{Folder78Cyclotomic.lean\#L69}{Phi_mod_p}, \gap{Folder78Reductions.lean\#L230}{Psi_mod_prime_pow}, \gap{Folder78Reductions.lean\#L269}{Psi_prime_pow_mod}.}
\begin{equation}\label{eq:123}
\Phi_n\equiv\Phi_{n'}^{\varphi(p^r)},\qquad
\Psi_{p^r}\equiv(U-2)^{\varphi(p^r)/2}\pmod p\quad(p^r\ne2).
\end{equation}
The first congruence (p.~123) is the analogue, for primitive roots, of Gauss's~\eqref{eq:360}. The second (p.~124), for $p^r=7$, gives $\Psi_7\equiv(U-2)^3$: this is the root missing from article~367, with its multiplicity. When he copies out the case $r=1$ at the foot of page~124, Grothendieck writes $T-1$ for $T-2$; the general formula, a few lines above, is right\footnote{Lean: \gap{Folder78Cyclotomic.lean\#L131}{page124_fails}.}. Page~125 draws the arithmetical consequence: the ring $\Z[U]/(\Psi_p)$ is \'etale over $\Z$ at the primes other than~$p$, and ramified at~$p$ (this needs $p\ge5$), where there is only \q{une seule racine}\footnote{Lean: \gap{Folder78Reductions.lean\#L355}{page125_etale}, for the first part.}.

On page~127 he computes a norm,
\[
N(\alpha-2)=(-1)^{p'}\,\Psi_p(2)=(-1)^{p'}\,\Phi_p(1)=(-1)^{p'}p,\qquad p'=\tfrac{p-1}2,
\]
and below it he writes, in a box and with a question mark, \q{$F_p(2)=p$\,?}, where $F_p$ is our $\Psi_p$, beside the sum $8+4-4-1$. That sum is the value of $\Psi_7$ at~$2$, the one missing from Gauss's example. The equality holds, and the line above proves it\footnote{Lean: \gap{Folder78Cyclotomic.lean\#L150}{Psi_prime_eval_two}. The statement is also \cite[Lemma~6]{emmrich}.}: put $T=1$ in~\eqref{eq:psi},
\begin{equation}\label{eq:two}
\Psi_p(2)=\Phi_p(1)=1+1+\dots+1=p .
\end{equation}
So $2$ is a root of $\Psi_p$ modulo~$p$ for every odd prime~$p$, and it is the only one. Over $\mathbb R$ the equality can be seen on the polygon itself. Since $2-\alpha_k=|1-\zeta^k|^2$, it says that the squares of the $(p-1)/2$ lengths of the sides and diagonals of a regular $p$-gon of radius~$1$ have the product~$p$ (Figure~\ref{fig:chords}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}
\draw[gray!60] (0,0) circle (1.9);
\draw[gray!70] (90:1.9) \foreach \j in {1,...,6} { -- ({90+\j*360/7}:1.9)} -- cycle;
\draw[very thick] (90:1.9) -- ({90+360/7}:1.9) node[midway,above left=-1pt] {\small$d_1$};
\draw[very thick,dashed] (90:1.9) -- ({90+2*360/7}:1.9) node[pos=.62,right=1pt] {\small$d_2$};
\draw[very thick,densely dotted] (90:1.9) -- ({90+3*360/7}:1.9) node[pos=.62,right=1pt] {\small$d_3$};
\foreach \j in {0,...,6} \fill ({90+\j*360/7}:1.9) circle (1.9pt);
\node[anchor=west,align=left] at (3.1,0.1) {$d_k^2=|1-\zeta^k|^2=2-\alpha_k$\\[6pt] $d_1^2\approx0.753,\quad d_2^2\approx2.445,\quad d_3^2\approx3.802$\\[6pt] $d_1^2\,d_2^2\,d_3^2=\Psi_7(2)=8+4-4-1=7$};
\end{tikzpicture}
\caption{The value $\Psi_7(2)=7$ on the heptagon of radius $1$.}
\label{fig:chords}
\end{figure}

\section{The heptagon over a finite field}

What becomes of the heptagon when $\alpha=2$? Relation~\eqref{eq:rec} would read $s_{j+1}+s_{j-1}=2s_j$, and the vertices would be equally spaced on a line. But it supposes an origin at the centre, and for $\alpha=2$ page~95 notes: \q{Pas de centre}. Without a centre, what remains is that the vector $s_{j+1}-2s_j+s_{j-1}$ is constant. The conic circumscribed to the polygon is then a parabola (page~99), and on page~100, in characteristic other than~$2$, Grothendieck writes the rotation in the coordinates $v=x-y$, $w=x+y$ as the affine map $u(v,w)=(v+1,\,1+2v+w)$, so that on the parabola $w=v^2$
\[
(v,\,v^2)\longmapsto(v+1,\,(v+1)^2),
\]
that is, the translation \q{$v\mapsto v+1$\,!}. Regular is meant here in the affine sense: the vertices form one orbit of an affine map. In characteristic~$p$ this translation has order~$p$: starting from a point with coordinates in $\F_p$, it gives a regular polygon\footnote{Lean: \gap{Folder78Polygons.lean\#L546}{orderOf_u_two}. These polygons are known in finite geometry, see \cite[\S2]{korchmaros}.} with $p$ vertices, the $p$ points $(m,m^2)$. The linear part of the rotation has determinant~$1$ and trace $2=\alpha$.

Two recent texts by Alderliefste also start from folder~78: one contains the second congruence of~\eqref{eq:123} for $p^r=p$ \cite[Theorem~A]{alderliefste11}, the other this polygon with $p$ vertices \cite[Prop.~4.35]{alderliefste03}.

The parabola gives Gauss's example a geometric form, in which $7$ takes its place between $7n-1$ and $7n+1$.

\begin{proposition}\label{prop:sl}
Let $n$ be an odd prime and $p$ a prime. Then $\Psi_n$ has a root in $\F_p$ if and only if $n$ divides one of the three numbers $p-1$, $p$, $p+1$.
\end{proposition}

\begin{proof}
The product $(p-1)p(p+1)$ is the order of $\SL_2(\F_p)$. If $p=n$, then $2$ is a root by~\eqref{eq:two}. Let $p\ne n$. If $\alpha\in\F_p$ is a root, the matrix $\bigl(\begin{smallmatrix}0&-1\\1&\alpha\end{smallmatrix}\bigr)$ has determinant~$1$ and its eigenvalues are two distinct primitive $n$-th roots of unity $\xi$, $\xi^{-1}$ with $\xi+\xi^{-1}=\alpha$; it has order~$n$, which therefore divides the order of the group. Conversely, if $n$ divides this order, Cauchy's theorem gives an element of order~$n$. Its eigenvalues are $\xi$, $\xi^{-1}$ with $\xi^n=1$, and $\xi\ne1$, since otherwise its order would be $1$ or~$p$. So its trace $\xi+\xi^{-1}$ is a root of $\Psi_n$ in~$\F_p$.
\end{proof}

The three cases are three kinds of conic.\footnote{Lean: for Proposition~\ref{prop:sl}, \gaunew{990}{root_iff_two}, by another route: if $\xi+\xi^{-1}$ is in $\F_p$, then $\xi^p=\xi$ or $\xi^p=\xi^{-1}$.} If $n$ divides $p+1$ and $p$ is odd, the vertices lie on a conic $x^2-dy^2=1$ with $d$ not a square, which has $p+1$ points over~$\F_p$; if $n=p$, on a parabola, with $p$ points; if $n$ divides $p-1$, on the hyperbola $xy=1$, with $p-1$ points, where the rotation is $(x,y)\mapsto(\xi x,\xi^{-1}y)$. In Figure~\ref{fig:conics} the heptagon takes $7$ of the $14$ points modulo~$13$, all $7$ modulo~$7$, and $7$ of the $28$ modulo~$29$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}
\begin{scope}[scale=0.31]
\foreach \i in {-6,...,6} {\draw[gray!30] (\i,-6)--(\i,6); \draw[gray!30] (-6,\i)--(6,\i);}
\draw[gray!70] (-6,0)--(6,0) (0,-6)--(0,6);
\foreach \x/\y in {3/2,3/-2,-5/5,-5/-5,-4/1,-4/-1,-1/0} \draw[fill=white] (\x,\y) circle (6pt);
\foreach \x/\y/\j in {1/0/0,-3/2/1,4/1/2,5/5/3,5/-5/4,4/-1/5,-3/-2/6} {\fill (\x,\y) circle (7pt); \node at ($(\x,\y)+(0.62,0.66)$) {\scriptsize$\j$};}
\node at (0,-7.6) {\small $p=13$, $\alpha=7$};
\node at (0,-9.6) {\small $x^2-2y^2=1$, $14$ points};
\end{scope}
\begin{scope}[shift={(3.95,-1.86)},scale=0.62]
\foreach \i in {0,...,6} {\draw[gray!30] (\i,0)--(\i,6); \draw[gray!30] (0,\i)--(6,\i);}
\draw[gray!70] (0,0)--(6,0) (0,0)--(0,6);
\foreach \x/\y/\a in {0/0/45,1/1/45,2/4/45,3/2/135,4/2/45,5/4/45,6/1/45} {\fill (\x,\y) circle (3.5pt); \node at ($(\x,\y)+(\a:0.44)$) {\scriptsize$\x$};}
\node at (3,-0.8) {\small $p=7$, $\alpha=2$};
\node at (3,-1.78) {\small $y=x^2$, $7$ points};
\end{scope}
\begin{scope}[shift={(11.6,0)},scale=0.133]
\foreach \i in {-14,...,14} {\draw[gray!22] (\i,-14)--(\i,14); \draw[gray!22] (-14,\i)--(14,\i);}
\draw[gray!70] (-14,0)--(14,0) (0,-14)--(0,14);
\foreach \x/\y in {2/-14,3/10,4/-7,5/6,6/5,8/11,9/13,10/3,11/8,12/-12,13/9,14/-2,-14/2,-12/12,-11/-8,-10/-3,-8/-11,-7/4,-3/-10,-2/14,-1/-1} \draw[fill=white] (\x,\y) circle (12pt);
\foreach \x/\y/\j/\a in {1/1/0/45,7/-4/1/-45,-9/-13/2/135,-5/-6/3/-60,-6/-5/4/150,-13/-9/5/90,-4/7/6/45} {\fill (\x,\y) circle (14pt); \node at ($(\x,\y)+(\a:1.7)$) {\scriptsize$\j$};}
\node at (0,-17.7) {\small $p=29$, $\alpha=3$};
\node at (0,-22.3) {\small $xy=1$, $28$ points};
\end{scope}
\end{tikzpicture}
\caption{A regular heptagon over $\F_{13}$, $\F_7$ and $\F_{29}$. Black points are the vertices, numbered in the order of the rotation; white points are the other points of the conic. Residues run from $0$ to $6$ modulo~$7$, and from $-\frac{p-1}2$ to $\frac{p-1}2$ on the left and on the right.}
\label{fig:conics}
\end{figure}

\section{Before Gauss: B\"urgi, Kepler and Euler}

The cubic is older than Gauss's text. In the \emph{Harmonices mundi} of 1619 \cite[Book~I, Prop.~XLV, pp.~66--69 of the translation]{kepler}, Kepler reports the equation found by Jost B\"urgi for the side $s$ of the heptagon of radius~$1$:
\[
7-14s^2+7s^4-s^6=0 .
\]
He adds that B\"urgi finds three values, the side and the two diagonals, that is $d_1,d_2,d_3$ of Figure~\ref{fig:chords}. Kepler does not accept this as knowledge of the heptagon, since the equation gives no construction. The $7$ is already there, as the product of the three squares\footnote{Lean: \eul{294}{chord_equation}, \eul{334}{chord_roots}, \eul{362}{chord_prod}.}.

In a paper printed in 1751 \cite[\S\S~42--47, pp.~54--59]{euler}, Euler solves $x^7=1$ by radicals. He splits $x^6+\dots+x+1$ into three factors $x^2+ux+1$, where $u$ is a root of
\[
u^3-u^2-2u+1=0 ,
\]
that is, $\Psi_7(-u)=0$. Then he puts $v^2=u^2-4$ and finds
\[
v^6+7v^4+14v^2+7=0 .
\]
In these pages Euler speaks neither of the heptagon nor of congruences, but with $v^2=-s^2$ this is B\"urgi's equation. For $y=s^2$ it reads $y^3-7y^2+14y-7=0$. Since $y^3-7y^2+14y-7=-\Psi_7(2-y)$, all its coefficients but the first are divisible by~$7$, and the last is not divisible by~$49$: it is an Eisenstein polynomial\footnote{Lean: \eul{245}{factors}, \eul{253}{root_of_factor}, \eul{266}{equation_v} for Euler's equations, and \eul{367}{eisenstein}.} at~$7$, and modulo~$7$ it shows again the triple root $2$ of~$\Psi_7$. The next section extends this to all primes.

\section{All the equations for the periods}

So far, the heptagon. The same mechanism works for each of Gauss's equations. Let $\nu$ be an odd prime, $\nu-1=ef$, and let $Q$ be the monic polynomial of degree~$e$ whose roots are the $e$ periods of $f$ terms.

\begin{theorem}\label{thm:periods}
One has $Q\equiv(X-f)^e\pmod\nu$, and $\nu^2$ does not divide $Q(f)$. In particular $f$ is the only root of $Q$ modulo~$\nu$, and $Q(X+f)$ is an Eisenstein polynomial at~$\nu$.
\end{theorem}

\begin{proof}
Let $\zeta$ be a primitive $\nu$-th root of unity, $\pi=\zeta-1$, and $v$ the $\pi$-adic valuation of $\Z[\zeta]$. Recall that $v(\nu)=\nu-1$ and $\Z[\zeta]/(\pi)=\F_\nu$. A period is a sum $\eta=\sum_{k\in aH}\zeta^k$, where $H$ is the subgroup of order~$f$ of $\F_\nu^\times$ and $k$ is represented by an integer in $[1,\nu-1]$. As $\zeta\equiv1$, we have $\eta\equiv f\pmod\pi$, so $Q\equiv(X-f)^e$ modulo~$\pi$; the coefficients being integers, the congruence holds modulo~$\nu$.

For the second assertion, expand $\zeta^k=(1+\pi)^k$:
\[
\eta-f=\sum_{i\ge1}c_i\,\pi^i,\qquad c_i=\sum_{k\in aH}\binom ki .
\]
For $1\le i\le f$, the polynomial $i!\binom ki$ is monic of degree~$i$ in $k$, without constant term. Now $\sum_{k\in aH}k^j$ is zero modulo~$\nu$ if $1\le j<f$, and equals $f\,a^f$ if $j=f$. So $\nu$ divides $c_i$ for $i<f$, and $c_f\equiv f\,a^f/f!\not\equiv0$. The terms with $i<f$ have valuation at least $\nu-1+i>f$, hence $v(\eta-f)=f$. Taking the product over the $e$ periods, $v(Q(f))=ef=\nu-1=v(\nu)$: the integer $Q(f)$ is divisible by $\nu$ and not by~$\nu^2$.
\end{proof}

The theorem expresses the total ramification of $\nu$ in the field $\Q(\zeta)$ and its subfields, which is classical. Its first assertion is a special case of a known lemma: if $p$ is totally ramified in a number field of degree~$n$, the characteristic polynomial of any integer of the field is congruent to some $(X-b)^n$ modulo~$p$ \cite[Lemma~2.1]{freitas}. We have not found the second stated for the periods, after a short search that included \cite{gupta}\footnote{Lean: \gau{753}{equation_self}, \gau{859}{eval_self}, \gau{934}{eisenstein_self}, and \gau{970}{root_iff_all} for the criterion that follows. The Lean proof avoids valuations: it compares, modulo~$\nu$ and at $x=1$, the product of the $f-\eta$ with a multiple of the cyclotomic polynomial.}. The two extreme cases are in folder~78: $f=1$, the polynomial $\Phi_\nu$ itself, on page~125, and $f=2$ on pages 124 and~127. On page~125, beside the computation $N(\zeta-1)=p$, a small drawing shows the chord from $1$ to~$\zeta$; Figure~\ref{fig:chords} is its analogue for $f=2$. The theorem completes Gauss's criterion: \emph{if $e$ is a prime, the congruence $Q\equiv0\pmod p$ has a root if and only if $p=\nu$ or $p$ is an $e$-th power residue modulo~$\nu$.} Roots may coincide modulo~$p$ (an example is given below), but not all of them when $p$ is not a residue: the periods form a basis of the integers of their field, so their images cannot all be equal. Some cases:
\begin{itemize}
\item $e=2$, articles 365 and 366: for $\nu=4n\pm1$, the congruence $x^2+x\mp n\equiv0\pmod\nu$ has the double root $(\nu-1)/2$.
\item $f=2$, regular polygons: $Q=\Psi_\nu$, and we recover $\Psi_\nu\equiv(U-2)^{(\nu-1)/2}$. Here $Q(2)$ is equal to~$\nu$, by~\eqref{eq:two}.
\item $\nu=13$, $e=3$, $f=4$: $Q=x^3+x^2-4x+1$ and $Q(4)=65=5\cdot13$. So the equality $Q(f)=\nu$ is not general.
\end{itemize}

\begin{theorem}\label{thm:common}
Let $n=p^rn'$, where $p$ is a prime not dividing~$n'$. Let $H$ be a subgroup of $(\Z/n)^\times$ and $H'$ its image in $(\Z/n')^\times$. Let $Q_H$ be the monic polynomial whose roots are the periods $\sum_{j\in c}\zeta_n^j$ of the classes $c$ modulo~$H$, and $Q_{H'}=\sum_i a_iX^i$ the same for $\zeta_{n'}$ and~$H'$, of degree~$d$. Put $k=|H|/|H'|$ and $Q_{H'}^{[k]}=\sum_i a_ik^{d-i}X^i$. Then $e=\varphi(p^r)/k$ is an integer and
\[
Q_H\equiv\bigl(Q_{H'}^{[k]}\bigr)^{e}\pmod p .
\]
\end{theorem}

\begin{proof}
Let $s$ be a primitive $n'$-th root of unity in an algebraic closure of~$\F_p$; by~\eqref{eq:123}, it is a root of $\Phi_n$ modulo~$p$. A coefficient of $Q_H$ is an integer~$N$, and a polynomial with integral coefficients in~$\zeta_n$; this polynomial is congruent to $N$ modulo~$\Phi_n$, so its value at $s$ is $N$ modulo~$p$. Hence $Q_H\equiv\prod_c\bigl(X-\sum_{j\in c}s^j\bigr)$. As $s^{n'}=1$, the power $s^j$ depends only on $j$ modulo~$n'$, and each element of the image $c'$ of $c$ comes from exactly $k$ elements of~$c$: the sum over $c$ is $k$ times the period of~$c'$ at~$s$. Each class modulo~$H'$ is the image of the same number of classes modulo~$H$; counting the $\varphi(p^r)\varphi(n')$ elements of $(\Z/n)^\times$, this number is $\varphi(p^r)/k$.
\end{proof}

The roots of $Q_{H'}^{[k]}$ are $k$ times those of~$Q_{H'}$; if $p$ divides~$k$, then $Q_{H'}^{[k]}\equiv X^d$. The special cases are the formulas above:
\begin{itemize}
\item $n'=1$: the group $H'$ is trivial, $Q_{H'}=X-1$ and $k=|H|$. For $n=\nu$ and $|H|=f$, this is the congruence $Q\equiv(X-f)^e$ of Theorem~\ref{thm:periods}.
\item $H=\{1\}$: $k=1$ and $\Phi_n\equiv\Phi_{n'}^{\varphi(p^r)}$, Grothendieck's first congruence~\eqref{eq:123}.
\item $H=\{\pm1\}$ and $n\ge3$: the periods are the $2\cos(2\pi j/n)$ and $Q_H=\Psi_n$. If $n'\ge3$, then $k=1$ and $\Psi_n\equiv\Psi_{n'}^{\varphi(p^r)}$. If $n'=2$, then $k=2$, $Q_{H'}=X+1$ and $\Psi_n\equiv(U+2)^{\varphi(p^r)/2}$. If $n'=1$, then $k=2$ and $\Psi_{p^r}\equiv(U-2)^{\varphi(p^r)/2}$, his second congruence.
\end{itemize}
The congruence of Gauss's case left aside and the formulas of folder~78 are thus one statement, for periods of every kind. We have not found it stated in this form, after a search in TheoremSearch; it uses only the reduction of $x^n-1$ modulo~$p$\footnote{Lean: \gaunew{1424}{equation_mod_prime}, for any group~$H$, with \gaunew{1380}{classPer_reduce} for the periods. The statement in Lean is made for any polynomial $Q_H$ whose roots are the periods in every field.}.

Equal roots can also occur for $p\ne\nu$. For $\nu=31$ and $e=3$ one has $Q=x^3+x^2-10x-8\equiv x^2(x+1)\pmod2$. Frei shows how much this difficulty occupied Gauss \cite[pp.~185--186, 190--193]{frei}. In his diary, on 21~July 1797, Gauss writes that he has overcome the case where the equation for the periods has equal roots, \q{qui tam diu nos vexavit}, which troubled us for so long, by taking powers of a prime as moduli; the manuscript breaks off in article~375, in the middle of this study. Theorem~\ref{thm:periods} concerns the case left aside in article~360, $p=\nu$, where all the roots are equal.

\section{Two readings of one reduction}

The polynomial is the same, and so is the question of its roots in a finite field. Gauss supposes $p\ne\nu$ because in the other case $x^\nu-1$ becomes $(x-1)^\nu$, and there are no periods left to tell apart. For Grothendieck, who wants the regular polygons over every field, this case has a geometric content, the polygon inscribed in a parabola. Gauss ends article~367 by saying that for those who wish to go further these principles \q{viam saltem addigitare poterunt}, will at least be able to point out the way.

The comparison can also be read in the Lean code. The texts of Gauss, Grothendieck and Euler were formalised separately, in three repositories. Gauss's example, as he states it, is false in Lean: the proved statement has to add the case $p=7$ (\gau{711}{example_367}). Grothendieck's congruence of page~124, taken at $p=7$, gives $(U-2)^3$ (\gap{Folder78Reductions.lean\#L269}{Psi_prime_pow_mod}), and this is the factorisation proved on Gauss's side (\gau{982}{example_367_seven}). On the side of Euler and B\"urgi, \eul{367}{eisenstein} gives the same divisibility by~$7$. We made this comparison by reading the statements: no Lean theorem links the three repositories.

The comparison is ours. Propositions~\ref{prop:seven} and~\ref{prop:sl} and Theorems~\ref{thm:periods} and~\ref{thm:common} are known or follow easily from known facts, and we claim no priority for them. The congruences~\eqref{eq:123}, the norm of $\alpha-2$ and the parabola are in folder~78.

\subsection*{Sources and checks}
The passages of Gauss were compared with two digitised copies of the \emph{Werke}, the two equations of Euler with a scan of the original printing, Kepler was read in translation, and pages 49, 95, 99, 100, 114, 122--125 and 127 of folder~78 and page~32 of folder~75 with the facsimile. The transcription of the folder was made by a language model and has not been checked by a specialist. The question, the proofs, the Lean files and the text were worked out with a language model (Claude, Anthropic) under the author's direction. No specialist has read this note; the independent checks are the Lean proofs, linked at fixed versions, and a computation of $Q\bmod\nu$ and $Q(f)$ for the $59$ pairs $(\nu,e)$ with $\nu\le43$ and $e\le12$. The author received no funding for this work.

\subsection*{Acknowledgements}
We thank Vasily Ilin for LeanPool and for TheoremSearch.


\begin{thebibliography}{99}
\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}
\bibitem{cote78} A.~Grothendieck, \emph{[Polygones r\'eguliers et polyn\^omes cyclotomiques]: notes manuscrites}, Grothendieck archive, University of Montpellier, folder (\emph{cote}) 78, \url{https://grothendieck.umontpellier.fr/78.pdf}. Page numbers are those of the archive; the file has one cover sheet more.
\bibitem{cote75} A.~Grothendieck, \emph{Cours C4, DEA: notes manuscrites, lettre, tapuscrit}, 1977--1978, Grothendieck archive, University of Montpellier, folder 75, \url{https://grothendieck.umontpellier.fr/75.pdf}.
\bibitem{alderliefste11} F.~Alderliefste, \emph{Grothendieck's regular affine figures over rings: faces of the Farey polyhedra $\{3,N\}$ are recovered from their planes exactly for $N=3,5,7$}, Hexagon preprint, \href{https://hexagonmath.org/2612.00011v3}{hexagon:2612.00011v3}, 2026.
\bibitem{alderliefste03} F.~Alderliefste, \emph{The algebraic geometry of Alexander Grothendieck and its development. Book~IV: The Detour through Combinatorial Geometry}, Hexagon preprint, \href{https://hexagonmath.org/2612.03003v3}{hexagon:2612.03003v3}, 2026.
\bibitem{drake} D.~A.~Drake and K.~Keating, \emph{Ovals and hyperovals in Desarguesian nets}, Des. Codes Cryptogr. \textbf{31} (2004), 195--212, \href{https://arxiv.org/abs/math/0202115v2}{arXiv:math/0202115v2}.
\bibitem{emmrich} T.~Emmrich and S.~Kunis, \emph{Real and finite field versions of Chebotar\"ev's theorem}, preprint, \href{https://arxiv.org/abs/2506.02947v2}{arXiv:2506.02947v2}, 2025.
\bibitem{euler} L.~Euler, \emph{De extractione radicum ex quantitatibus irrationalibus}, Commentarii academiae scientiarum Petropolitanae \textbf{13} (1741--43), 1751, pp.~16--60 (E157).
\bibitem{frei} G.~Frei, \emph{The unpublished section eight: on the way to function fields over a finite field}, in C.~Goldstein, N.~Schappacher and J.~Schwermer (eds.), \emph{The Shaping of Arithmetic after C.~F.~Gauss's Disquisitiones Arithmeticae}, Springer, 2007, pp.~159--198, \href{https://doi.org/10.1007/978-3-540-34720-0_6}{doi:10.1007/978-3-540-34720-0\_6}.
\bibitem{freitas} N.~Freitas, A.~Kraus and S.~Siksek, \emph{Local criteria for the unit equation and the asymptotic Fermat's Last Theorem}, Proc. Natl. Acad. Sci. USA \textbf{118} (2021), no.~12, e2026449118, \href{https://arxiv.org/abs/2012.12666v2}{arXiv:2012.12666v2}.
\bibitem{gauss} C.~F.~Gauss, \emph{Disquisitiones generales de congruentiis. Analysis residuorum, caput octavum}, in \emph{Werke}, vol.~II, G\"ottingen, 1863, pp.~212--242.
\bibitem{gupta} S.~Gupta and D.~Zagier, \emph{On the coefficients of the minimal polynomials of Gaussian periods}, Math. Comp. \textbf{60} (1993), 385--398.
\bibitem{kepler} J.~Kepler, \emph{Harmonices mundi libri~V}, Linz, 1619; English translation by E.~J.~Aiton, A.~M.~Duncan and J.~V.~Field, \emph{The Harmony of the World}, American Philosophical Society, Philadelphia, 1997.
\bibitem{korchmaros} G.~Korchm\'aros and T.~Sz\H{o}nyi, \emph{Affinely regular polygons in an affine plane}, Contrib. Discrete Math. \textbf{3} (2008), no.~1.
\bibitem{lehmer} D.~H.~Lehmer, \emph{A note on trigonometric algebraic numbers}, Amer. Math. Monthly \textbf{40} (1933), 165--166.
\bibitem{maser} C.~F.~Gauss, \emph{Untersuchungen \"uber h\"ohere Arithmetik}, German translation by H.~Maser, Springer, Berlin, 1889.
\bibitem{vandervelde} S.~Vandervelde, \emph{A clean approach to rational cubic residues}, preprint, \href{https://arxiv.org/abs/math/0611151}{arXiv:math/0611151}, 2006.
\bibitem{watkins} W.~Watkins and J.~Zeitlin, \emph{The minimal polynomial of $\cos(2\pi/n)$}, Amer. Math. Monthly \textbf{100} (1993), 471--474.
\end{thebibliography}
\end{document}